\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,needspace}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,64,102}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Torsion on CM Elliptic Curves over Maximal Abelian Extensions},
  pdfsubject={Number theory},pdfauthor={},
  pdfkeywords={elliptic curves, complex multiplication, torsion points, maximal abelian extensions, ray class groups, quadratic L-functions}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Fab}{F^{\ab}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\OO}{\mathcal O}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\aaid}{\mathfrak a}
\newcommand{\dK}{\mathfrak d_K}
\newcommand{\N}{\mathrm N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textup{doi}\hspace{.25em}\nolinkurl{#1}}}}
\newcommand{\taglist}{Elliptic curves, complex multiplication, torsion points,
  maximal abelian extensions, ray class groups, quadratic $L$-functions}

\title[CM torsion over maximal abelian extensions]{Torsion on CM Elliptic Curves over\\ Maximal Abelian Extensions}
\date{}

\begin{document}
\begin{abstract}
Let $M(d)$ be the supremum of $\#E(F^{\mathrm{ab}})_{\mathrm{tors}}$
over number fields $F$ of degree $d$ and CM elliptic curves
$E/F^{\mathrm{ab}}$ whose CM field is not contained in $F$.
We prove that $M(d)\ll_{\varepsilon}d^{2+\varepsilon}$ for every
$\varepsilon>0$, answering Question 6.2 of Chou, Clark and Milosevic.
We give an exact formula for $M(d)$ in terms of the indices of
subgroups of ray class groups fixed by complex conjugation.
We show that the limit superior of
$M(d)/(d^2(\log\log d)^2)$ is at least $36e^{2\gamma}/\pi^2$
unconditionally and at most $144e^{2\gamma}/\pi^2$ under GRH for
primitive quadratic Dirichlet $L$-functions of negative discriminant.
The lower bound holds along a sequence with
$F\subset\mathbb R$ of odd degree and $E$ defined over $F$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $F$ be a number field and let $\Fab$ be its maximal abelian extension
in a fixed algebraic closure $\Qbar\subset\C$. How large can the torsion
subgroup of a CM elliptic curve over $\Fab$ be if we prescribe only the
degree of $F$? The first issue is whether $F$ contains the CM field
\[
  K_E=\End_{\Qbar}(E)\otimes_{\Z}\Q.
\]
If $K_E\subseteq F$ and $E$ is defined over $F$, then
every geometric torsion point of $E$ is rational over $\Fab$
\cite[Theorem II.2.3]{Sil}. We therefore impose the condition
$K_E\nsubseteq F$. We allow $E$ itself to be defined over $\Fab$,
without requiring a model over $F$.

Chou, Clark and Milosevic \cite[Theorem 1.1]{CCM} proved uniform boundedness
for CM curves over the cyclotomic extension $F(\mu_\infty)$ of each fixed
number field $F$. They asked whether the same conclusion holds over
$\Fab$ whenever $F$ contains no imaginary quadratic field
\cite[Question 6.2]{CCM}. We give an affirmative answer with a bound that
depends only on $[F:\Q]$. The condition $K_E\nsubseteq F$ also allows $F$
to contain other imaginary quadratic fields.

\subsection{Main results}
For $d\ge 1$ define
\begin{equation}\label{eq:def}
 M(d)=\sup_{\substack{[F:\Q]=d,\ E/\Fab\ \mathrm{CM}\\ K_E\nsubseteq F}}
           \#E(\Fab)_{\tors},
 \qquad
 \Lambda=\limsup_{d\to\infty}\frac{M(d)}{d^2(\log\log d)^2}.
\end{equation}
For an imaginary quadratic field $K$, let $M_K(d)$ denote the same
supremum with $K_E=K$. An empty supremum is zero, and finiteness will
follow from the proof.
All logarithms are natural, and $\gamma$ denotes Euler's constant.

\begin{hypothesis}[QGRH]\label{hyp:q}
For each negative fundamental discriminant $D$, every nontrivial zero of
$L(s,\chi_D)$ has real part $1/2$, where $\chi_D=(\frac{D}{\cdot})$ is
the Kronecker character.
\end{hypothesis}

\begin{theorem}\label{thm:main}
For every $\ep>0$ one has $M(d)\ll_{\ep}d^{2+\ep}$. Moreover,
\begin{equation}\label{eq:main}
 \Lambda\ge \frac{36e^{2\gamma}}{\pi^2}
 \quad\text{unconditionally},\qquad
 \Lambda\le \frac{144e^{2\gamma}}{\pi^2}
 \quad\text{under QGRH}.
\end{equation}
The lower bound holds along a sequence of odd degrees with
$F\subset\R$ and $E/F$ having maximal CM order.
\end{theorem}

The exponent $2$ in the unconditional estimate cannot be decreased.
Under QGRH the two constants in \eqref{eq:main} differ by a factor of
four. In particular, the theorem gives the upper order of $M(d)$, while
leaving the value of $\Lambda$ open. For comparison, Clark and Pollack
\cite{CP} determined the upper order $d\log\log d$ for CM torsion over
number fields of degree $d$. In \eqref{eq:def} the degree measures the
base of the infinite extension over which the points are rational.

\begin{theorem}\label{thm:fixed}
For each fixed imaginary quadratic field $K$ one has, unconditionally,
\[
  0<\limsup_{d\to\infty}
      \frac{M_K(d)}{d^2\log\log d}<\infty .
\]
\end{theorem}

Thus no finite collection of CM fields accounts for the lower bound in
Theorem~\ref{thm:main}. The same distinction between fixed and varying
fields appears in the proof. Split primes govern the growth for fixed
$K$, whereas small values of quadratic $L$-functions produce the larger
order in \eqref{eq:main}.

\subsection{A degree criterion}
For a nonzero integral ideal $\mm$ of $\OK$ satisfying $\bar\mm=\mm$,
complex conjugation $c$ acts on the ray class group $\Cl_{\mm}(K)$.
Write
\[
 I_K(\mm)=[\Cl_{\mm}(K):\Cl_{\mm}(K)^c].
\]
This index gives an exact description of the extremal problem.

\begin{theorem}\label{thm:criterion}
Let $d\ge 1$ and fix $K$ and $\mm$ as above. There exist a number field
$F$ of degree $d$ with $K\nsubseteq F$ and an $\OK$-CM elliptic curve
$E/\Fab$ with $E[\mm]\subseteq E(\Fab)$ if and only if $I_K(\mm)\mid d$.
Whenever the divisibility holds, one may take $F\subset\R$. In particular,
\begin{equation}\label{eq:extremum}
 M_K(d)=
 \max_{\substack{0\ne\mm\subseteq\OK,\ \bar\mm=\mm\\ I_K(\mm)\mid d}}\N\mm,
 \qquad M(d)=\max_K M_K(d),
\end{equation}
where $K$ runs over imaginary quadratic fields and the maximum of an
empty set of ideal norms is taken to be zero.
\end{theorem}

The necessity follows by intersecting a ray class field with $F$.
For the converse we construct a real field of degree $I_K(\mm)$ and
use a twist to make the full $\mm$-torsion rational over its maximal
abelian extension. Section~\ref{sec:degrees} proves both directions and
also treats singular moduli. Section~\ref{sec:index} computes the index
when $\OK^\times=\{\pm1\}$ and bounds it for every $K$.
Section~\ref{sec:uncond} proves finiteness, completes
\eqref{eq:extremum} and treats fixed CM fields.
Sections~\ref{sec:lower} and~\ref{sec:upper} prove the two bounds
in \eqref{eq:main}.

\section{Abelian intersections and torsion modules}\label{sec:degrees}

\subsection{The intersection argument}
The following observation applies to both ring class fields and ray
class fields. It accounts for the exact degree in
Theorem~\ref{thm:criterion}.

\begin{lemma}\label{lem:intersection}
Let $K$ be imaginary quadratic. Suppose that $R/\Q$ is finite Galois,
$K\subseteq R$, and $A=\Gal(R/K)$ is abelian. Let $c$ be complex
conjugation on $R$. If $R\subseteq\Fab$ and $K\nsubseteq F$, then
\begin{equation}\label{eq:divisibility}
  [A:A^c]\mid [F\cap R:\Q]\mid [F:\Q].
\end{equation}
Conversely, for every positive multiple $d$ of $[A:A^c]$ there is a
field $F\subset\R$ of degree $d$ such that $R\subseteq\Fab$.
\end{lemma}

\begin{proof}
We have $G=\Gal(R/\Q)=A\rtimes\langle c\rangle$ since $c$ acts
nontrivially on $K$. Restriction identifies $\Gal(FR/F)$ with
$U=\Gal(R/(F\cap R))$. This subgroup is abelian and is not contained in
$A$, since otherwise $K\subseteq F\cap R$. Any element of $U\setminus A$
acts on $A$ by the same conjugation as $c$. It centralizes $U\cap A$,
so $U\cap A\subseteq A^c$. As $AU=G$, we obtain
\[
   [A:A^c]\mid [A:U\cap A]=[G:U]=[F\cap R:\Q].
\]

For the converse put $F_0=R^{A^c\times\langle c\rangle}$. This is a
subfield of $\R$ of degree $[A:A^c]$, and $R/F_0$ is abelian. Write
$d=m[F_0:\Q]$ and choose a rational prime $\ell$ unramified in $F_0$.
Then $X^m-\ell$ is Eisenstein at any prime of $F_0$ above $\ell$.
Adjoining its positive real root gives a field $F\subset\R$ of degree
$d$. The extension $FR/F$ is abelian, as required.
\end{proof}

\subsection{Singular moduli}
For an imaginary quadratic order $\OO$ in $K$, put
$A_{\OO}=\Pic(\OO)$ and $m(\OO)=[A_{\OO}:A_{\OO}[2]]$.
If $j$ is a singular modulus of order $\OO$, its ring class field
$H=K(j)$ is Galois over $\Q$. Under the Artin isomorphism
$\Gal(H/K)\simeq A_{\OO}$, conjugation acts by inversion
\cite[\S3.2]{CCM}. Every imaginary quadratic field is contained in
$\Fab$, since $FK/F$ has degree at most two. Consequently
Lemma~\ref{lem:intersection} gives
\begin{equation}\label{eq:ring}
  j\in\Fab,\quad K\nsubseteq F
  \quad\Longrightarrow\quad
  m(\OO)\mid [F\cap H:\Q]\mid [F:\Q].
\end{equation}

\begin{corollary}\label{cor:singular}
For a number field $F$ the following conditions are equivalent.
\begin{enumerate}
\item[(i)] $F$ contains no imaginary quadratic field.
\item[(ii)] $\Fab$ contains only finitely many singular moduli.
\item[(iii)] The orders of $E(\Fab)_{\tors}$ are uniformly bounded as
$E$ ranges over all CM elliptic curves defined over $\Fab$.
\end{enumerate}
\end{corollary}

\begin{proof}
Under (i), \eqref{eq:ring} bounds $m(\OO)$ by $[F:\Q]$ for every
singular modulus in $\Fab$. By \cite[Lemma 3.1]{CCM} only finitely many
orders have bounded $m(\OO)$, and each contributes finitely many
singular moduli. This proves (ii). The implication from (ii) to (iii)
is \cite[Theorem 6.3(b)]{CCM}. Section~\ref{sec:uncond} gives an
independent quantitative proof of (iii) under (i).

Suppose now that $K\subseteq F$ is imaginary quadratic. For each
$f\ge 1$, the ring class field of $\Z+f\OK$ is abelian over $K$ and
therefore lies in $\Fab$. The resulting singular moduli for different
$f$ are distinct, so (ii) fails. Moreover, for each $N\ge 1$ the ray
class field of $N\OK$ lies in $\Fab$. Lemma~\ref{lem:realize} below
gives a curve over this ray class field with all its $N$-torsion
rational. Thus (iii) fails as well.
\end{proof}

\subsection{Reduction to the maximal order}
In the remainder of the paper set
\[
  D=\disc(K),\quad Q=|D|,\quad h_K=\#\Cl(K),\quad
  w_K=\#\OK^\times,\quad L_D=L(1,\chi_D).
\]
The analytic class number formula for $K$ reads
\begin{equation}\label{eq:class}
  h_K=\frac{w_K\sqrt Q}{2\pi}\,L_D.
\end{equation}
For a nonzero integral ideal $\aaid$ of $\OK$, write $R_K(\aaid)$
for its ray class field and $\N\aaid=\#(\OK/\aaid)$ for its norm.

\begin{lemma}\label{lem:ascent}
Let $T=\Fab$ and let $E/T$ have CM by an order in $K$. There is an
$\OK$-CM elliptic curve $E'/T$ such that every finite subgroup of
$E(T)_{\tors}$ has order at most $\#E'(T)_{\tors}$.
\end{lemma}

\begin{proof}
Choose a number field $M_0\subset T$ containing $K$ over which $E$
is defined. If the order has conductor $f$, take the canonical
ascending isogeny $E\to E'$ of degree $f$ over $M_0$, with target
of conductor one \cite[\S1.2]{BC}. Given a finite torsion subgroup
$S$, choose a number field $M_0\subseteq M\subset T$ containing
the coordinates of its points. The same isogeny is the canonical
one after base change to $M$. The isogeny torsion theorem of
Bourdon and Clark \cite[Theorem 1.3]{BC} gives
\[
   \#S\le \#E(M)_{\tors}\le \#E'(M)_{\tors}\le \#E'(T)_{\tors}.
\]
The target $E'$ is independent of $S$.
\end{proof}

\subsection{Rational torsion of bounded exponent}
For an $\OK$-CM curve $E$, the subgroup $E[\aaid]$ annihilated by
$\aaid$ is free of rank one over $\OK/\aaid$. For a normalized Weber
function $h$ the main theorem of complex multiplication gives
\begin{equation}\label{eq:weber}
 K(j(E),h(E[\aaid]))=R_K(\aaid).
\end{equation}
We use the Weber function defined over the field of the model, whose
geometric fibers are the $\OK^\times$-orbits. See
\cite[Theorem II.5.6]{Sil} and
\cite[Lemma 2.4 and Theorems 2.6 and 2.8]{BC}. For the unit ideal we use
$E[\OK]=\{0\}$ and $R_K(\OK)=K(j(E))$.

\begin{lemma}\label{lem:module}
Let $T\subseteq\Qbar$ contain $K$ and all roots of unity, and let $E/T$
have CM by $\OK$. For every integer $m\ge1$ there is a unique ideal
$\mm\mid m\OK$ such that $E(T)[m]=E[\mm]$. It satisfies
$\bar\mm=\mm$ and $R_K(\mm)\subseteq T$. More explicitly,
\begin{equation}\label{eq:module}
 \mm=n\OK\prod_{p\mid r}\pp_p,\qquad
 n\mid m,\quad r\mid\rad(Q),\qquad
 \#E(T)[m]=\N\mm=n^2r,
\end{equation}
where $\pp_p$ is the unique prime above a ramified prime $p$.
The integers $n$ and $r$ need not be coprime.
\end{lemma}

\begin{proof}
All endomorphisms are defined over $T$ because $K\subseteq T$.
The submodule $E(T)[m]$ of $E[m]\simeq\OK/m\OK$ is the kernel of
an ideal $\mm\mid m\OK$, uniquely determined by its annihilator.
Indeed, on each prime-power factor the submodules form the chain of
powers of the maximal ideal.

Only split primes require a check of conjugation stability. Write
$p\OK=\pp\bar\pp$ and suppose that the $p$-part is
$E[\pp^a]\oplus E[\bar\pp^{a'}]$ with $a\ge a'$. If $a>0$, consider
the two free rank-one $\Z/p^a\Z$-summands of $E[p^a]$. The group
$\Gal(\Qbar/T)$ preserves both and acts trivially on the first. By the Weil pairing its
determinant is the cyclotomic character, which is trivial over $T$.
The second summand is therefore fixed as well, forcing $a'=a$.

Factoring out equal powers at split primes and using
$\pp_p^2=p\OK$ at ramified primes gives \eqref{eq:module}.
Finally, $j(E)$ and all the Weber values in \eqref{eq:weber} for
$\aaid=\mm$ belong to $T$.
\end{proof}

\subsection{Realizing a prescribed module}
The following converse uses the freedom to vary the twist. We give the
argument also for the two CM fields with extra units.

\begin{lemma}\label{lem:realize}
For every nonzero integral ideal $\mm$ of $\OK$ there is an $\OK$-CM
elliptic curve over $R_K(\mm)$ with all its $\mm$-torsion rational over
that field.
\end{lemma}

\begin{proof}
Set $R=R_K(\mm)$. Choose $E_0$ over the Hilbert class field
$K(j(\C/\OK))\subseteq R$ with $j$-invariant $j(\C/\OK)$. The unit
ideal is immediate. Otherwise choose a generator $P$ of
$E_0[\mm]$ as an $\OK/\mm$-module. By \eqref{eq:weber}, $h(P)\in R$,
so each Galois conjugate of $P$ over $R$ has the form $uP$ for some
$u\in\OK^\times$. Since $R$ contains $K$, the action is $\OK$-linear.
The character giving this action therefore takes values in
\[
  W=\im\bigl(\OK^\times\longrightarrow(\OK/\mm)^\times\bigr).
\]

Let $s=\#W$ and $w=w_K$. Identifying $\OK^\times$ with $\mu_w$ and
$W$ with $\mu_s$, we may write the quotient map as $z\mapsto z^{w/s}$.
The induced map on continuous characters of $\Gal(\Qbar/R)$ is
surjective. Indeed, $\mu_w\subset R$, and Kummer theory identifies it
with the natural surjection
\[
  R^\times/(R^\times)^w\longrightarrow R^\times/(R^\times)^s .
\]
Lift the inverse of the Galois character on $E_0[\mm]$ to a character
with values in $\Aut(E_0)=\OK^\times$. Twisting the descent action by
this character makes it trivial on $E_0[\mm]$. The descended curve
has the required torsion. This is the twisting argument of
\cite[\S\S1 and 5]{BC} applied to an ideal of the maximal order.
\end{proof}

\begin{proof}[Proof of the degree criterion in Theorem~\ref{thm:criterion}]
Stability of $\mm$ under conjugation makes $R_K(\mm)$ Galois over
$\Q$. Artin reciprocity identifies conjugation on $\Gal(R_K(\mm)/K)$
with conjugation of ideals on $\Cl_{\mm}(K)$. If $E[\mm]$ is rational
over $\Fab$, then \eqref{eq:weber} gives $R_K(\mm)\subseteq\Fab$.
Lemma~\ref{lem:intersection} gives the divisibility. Conversely, if
$I_K(\mm)\mid d$, the same lemma places $R_K(\mm)$ inside $\Fab$ for
some $F\subset\R$ of degree $d$. Base change of the curve supplied by
Lemma~\ref{lem:realize} proves sufficiency. We return to the maxima in
\eqref{eq:extremum} after proving finiteness.
\end{proof}

\section{The index of the fixed ray classes}\label{sec:index}

Let $\bar\mm=\mm$ and use the unique factorization in
\eqref{eq:module}. Write
\[
 P_D(n)=\prod_{p\mid n}\left(1-\frac{\chi_D(p)}p\right),
 \quad V=(\OK/\mm)^\times,\quad
 W=\im(\OK^\times\to V),\quad A=\Cl_{\mm}(K).
\]
We take $V$ to be trivial for $\mm=\OK$. The ray class sequence
\begin{equation}\label{eq:sequence}
 1\longrightarrow V/W\longrightarrow A
  \longrightarrow\Cl(K)\longrightarrow 1
\end{equation}
is equivariant for conjugation. Two effects enter the computation of
$[A:A^c]$. An invariant ideal class need not admit a fixed ray lift,
and a fixed element of $V/W$ need not have a fixed representative in
$V$. Define
\[
 H=\#\im(A^c\longrightarrow\Cl(K)),\qquad
 e=\#\{w\in W:\bar v=wv\ \text{for some }v\in V\}.
\]
For each such $w$ the solutions form one coset of $V^c$. Counting
fixed classes in \eqref{eq:sequence} therefore gives
\begin{equation}\label{eq:eH}
 \#(V/W)^c=\frac{e\,\#V^c}{\#W},
 \qquad I_K(\mm)=\frac{h_K[V:V^c]}{eH}.
\end{equation}

\subsection{Residue units}
For each ramified rational prime $p$ put $\delta_p=v_p(D)$ and
$b_p=v_{\pp_p}(\mm)$, with $v_{\pp_p}(\pp_p)=1$. Thus
$\delta_p=1$ for odd $p\mid D$, while $\delta_2\in\{2,3\}$ if $2\mid D$.
Set
\[
  \lambda_p(b)=\max\{0,\lceil (b-\delta_p)/2\rceil\}.
\]

\begin{lemma}\label{lem:units}
The local contribution to $[V:V^c]$ from $p^a\OK$ for $p\nmid D$
is $p^a(1-\chi_D(p)/p)$ when $a\ge1$. The contribution from
$\pp_p^b$ for $p\mid D$ is $p^{\lambda_p(b)}$. In particular,
\begin{equation}\label{eq:units}
  \tfrac12 nP_D(n)\le [V:V^c]\le nP_D(n).
\end{equation}
\end{lemma}

\begin{proof}
Choose an integral basis $1,\omega$ with $\omega-\bar\omega=\sqrt D$.
If $p\nmid D$, the class of $x+y\omega$ modulo $p^a\OK$ is fixed
exactly when $p^a\mid y$. The fixed unit group thus has order
$p^{a-1}(p-1)$. The full unit group has order $p^{2a-2}(p-1)^2$ for
split $p$ and $p^{2a-2}(p^2-1)$ for inert $p$. Division gives the
first assertion.

For $p\mid D$ and $b\ge1$ put $B=\OK/\pp_p^b$. Both $B$ and $B^c$
map onto $\mathbb F_p$, and in each ring the units are exactly the
elements with nonzero residue. The unit index is therefore the additive
index $[B:B^c]$. The image of $1-c$ on $B$ is generated additively
by $\sqrt D$. Since $v_{\pp_p}(\sqrt D)=\delta_p$ and
$v_{\pp_p}(p)=2$, this image has order $p^{\lambda_p(b)}$.

For odd ramified $p$ we have $\lambda_p(b_p)=\lfloor b_p/2\rfloor
=v_p(n)$. At $2$ the exponent can decrease by at most one. Applying the
Chinese remainder theorem proves \eqref{eq:units}.
\end{proof}

\subsection{The ordinary class group and a uniform bound}
Write $K=\Q(\sqrt u)$ with $u<0$ squarefree. Thus $D=u$ or $D=4u$.
Denote by $\omega(Q)$ the number of distinct prime divisors of $Q$.

\begin{lemma}\label{lem:classes}
The group $\Cl(K)^c$ equals $\Cl(K)[2]$ and has order
$2^{\omega(Q)-1}$. For $D<-4$ the ramified prime classes generate it
with just one relation over $\mathbb F_2$, supported on
$\mathcal R=\{p:p\mid u\}$.
\end{lemma}

\begin{proof}
Conjugation acts by inversion because $\aaid\bar\aaid$ is principal.
For a fixed class write $\bar\aaid=(\alpha)\aaid$. Taking norms gives
$\alpha\bar\alpha=1$. Hilbert's Theorem 90 yields
$\alpha=\beta/\bar\beta$, so $(\beta)\aaid$ is a conjugation-invariant
ideal. Modulo rational principal ideals, such an ideal is a product
of distinct ramified primes.

Suppose $D<-4$. If a product of distinct ramified primes is $(z)$,
then $\bar z/z\in\{\pm1\}$. In the first case $z\in\Q^\times$ and all
ramified valuations are even. In the second case $z\in\Q^\times\sqrt u$,
so the odd valuations occur exactly at $p\mid u$. The latter relation
is realized by $(\sqrt u)=\prod_{p\mid u}\pp_p$. This proves the count.
For $D=-3,-4$ the class number is one and the count still holds.
\end{proof}

\begin{corollary}\label{cor:coarse}
For every imaginary quadratic field $K$ one has
\begin{equation}\label{eq:coarse}
  \frac{h_KnP_D(n)}{6\cdot 2^{\omega(Q)}}\le I_K(\mm)
   \le h_K nP_D(n).
\end{equation}
\end{corollary}

\begin{proof}
In \eqref{eq:eH} we have $1\le e\le\#W\le6$ and
$1\le H\le 2^{\omega(Q)-1}$ by Lemma~\ref{lem:classes}.
Apply \eqref{eq:units}.
\end{proof}

\subsection{Which classes have fixed ray lifts?}
For the rest of this section assume $D<-4$. Put
\[
 \mathcal S=\{p\mid D:b_p<\delta_p\},\qquad
 \eta=\ind_{\mathcal R\subseteq\mathcal S},\qquad
 \tau=\ind_{\mm\mid 2\OK}.
\]
Here $\ind$ denotes the indicator of the stated condition. We will see
that the relation counted by $\eta$ cancels from the product $eH$.

\begin{lemma}\label{lem:lifts}
The image of $A^c$ in $\Cl(K)$ is generated by the classes of
$\pp_p$ for $p\in\mathcal S$. Moreover,
\begin{equation}\label{eq:lifts}
 H=2^{\#\mathcal S-\eta},\qquad
 e=2^{\eta-\tau},\qquad eH=2^{\#\mathcal S-\tau}.
\end{equation}
\end{lemma}

\begin{proof}
We first record a local fact. For a ramified prime $p$ and
$x\in K_{\pp_p}^{\times}$ of odd valuation one has
\begin{equation}\label{eq:odd}
 v_{\pp_p}(x/\bar x-1)=\delta_p-1.
\end{equation}
For a local unit $z$, the integral basis used in Lemma~\ref{lem:units}
shows that $v_{\pp_p}(z/\bar z-1)\ge\delta_p$. Write
$x=p^j\pi z$ with a uniformizer $\pi$. If $p\mid u$, take
$\pi=\sqrt u$, so $\pi/\bar\pi=-1$. This gives valuation $0$ at odd
$p$ and $2$ at $p=2$ with $\delta_2=3$. In the remaining case
$p=2$ and $\delta_2=2$, we have $u\equiv3\pmod4$. Take
$\pi=1+\sqrt u$, whose norm $1-u$ has $2$-adic valuation one.
Then $(\pi-\bar\pi)/\bar\pi$ has $\pp_2$-valuation one.
Multiplication by $z/\bar z$ leaves these valuations unchanged.

\smallskip
\noindent\emph{The image in the class group.}
Represent an element of $A^c$ by an ideal $\aaid$ prime to $\mm$.
Then $\bar\aaid=(\alpha)\aaid$ with $\alpha\equiv1\bmod\mm$.
As in Lemma~\ref{lem:classes}, write $\alpha=\beta/\bar\beta$ and
set $J=(\beta)\aaid$. For $p\mid D$ with $b_p\ge\delta_p$, the
valuation of $J$ at $\pp_p$ is that of $\beta$ and must be even by
\eqref{eq:odd}. Reducing $J$ modulo rational principal ideals leaves
only primes indexed by $\mathcal S$.

Conversely, if $b_p=0$, the ideal $\pp_p$ itself gives a fixed ray
class. If $0<b_p<\delta_p$, choose $\beta\in\OK$ of valuation one at
$\pp_p$ and congruent to $1$ at every other prime power in $\mm$.
These conditions follow from the Chinese remainder theorem, prescribing
a uniformizer modulo $\pp_p^2$ at $\pp_p$. By \eqref{eq:odd},
$\beta/\bar\beta\equiv1\bmod\pp_p^{b_p}$, and the same congruence
holds at the remaining factors because $\bar\mm=\mm$. Thus
$(\beta)^{-1}\pp_p$ is prime to $\mm$ and gives a fixed ray lift.
Lemma~\ref{lem:classes} now gives the formula for $H$.

\smallskip
\noindent\emph{The sign in the unit quotient.}
If $\mm\mid2\OK$, then $W$ is trivial and $\mathcal R\subseteq\mathcal S$,
so $e=1$ and $\eta=\tau=1$. Otherwise $W=\{\pm1\}$, and $e=2$
exactly when a unit $v\bmod\mm$ satisfies $\bar v=-v$.
At an odd ramified prime dividing $\mm$ this is impossible after
reduction to $\mathbb F_p$. If $2\mid u$, every unit at $\pp_2$
has the form $a+b\sqrt u$ with $a\in\Z_2^\times$ and $b\in\Z_2$.
Its trace $2a$ has valuation two, so the sign condition requires
$b_2<3$. These restrictions say precisely that
$\mathcal R\subseteq\mathcal S$. They suffice as well. Use $\sqrt u$
at all factors where it is a unit and use $1$ at $\pp_2$ if $2\mid u$
and $0<b_2\le2$. The Chinese remainder theorem combines these choices
to give $v$. This proves the assertion about $e$ and hence
\eqref{eq:lifts}.
\end{proof}

\Needspace{12\baselineskip}
\subsection{The exact formula and the ramified factors}
Let $s$ be the number of odd ramified primes $p$ with $b_p=0$.
For odd $D$ put $q_2=0$. For even $D$ abbreviate
$b=b_2$, $\delta=\delta_2$, and put
\[
 q_2=\ind_{b<\delta}+\lfloor b/2\rfloor-\lambda_2(b).
\]

\begin{proposition}\label{prop:exact}
If $D<-4$, then
\begin{equation}\label{eq:exact}
  I_K(\mm)=\frac{h_K nP_D(n)}{2^{s+q_2-\tau}}.
\end{equation}
In particular, for $I_K(\mm)\mid d$ we have
\begin{equation}\label{eq:weight}
 \N\mm\le
  \frac{\pi^2 d^2\,\kappa(D,\mm)}{\{L_D P_D(n)\}^2},
 \qquad
 \kappa(D,\mm)=\frac{r\,4^{s+q_2}}{Q}
 \le\prod_{\substack{p\mid D\\p\le3}}(1+1/p)^2 .
\end{equation}
\end{proposition}

\begin{proof}
Substitute Lemmas~\ref{lem:units} and~\ref{lem:lifts} into
\eqref{eq:eH}. For odd $D$ one has $\#\mathcal S=s$ and
$[V:V^c]=nP_D(n)$. For even $D$ the count increases by
$\ind_{b<\delta}$ and the unit index acquires the factor
$2^{\lambda_2(b)-\lfloor b/2\rfloor}$. This proves \eqref{eq:exact}.
Since $h_K=\sqrt Q\,L_D/\pi$ and $d\ge I_K(\mm)$, dropping the
factor $2^\tau$ in the numerator gives
\[
 n\le\frac{\pi d\,2^{s+q_2}}{\sqrt Q\,L_D P_D(n)}.
\]
Square and multiply by $r$ to obtain the first part of \eqref{eq:weight}.

Write $\kappa=\prod_{p\mid D}\kappa_p$. For odd $p\mid D$ the factor is
$4/p$ if $b_p=0$, $1$ if $b_p$ is odd, and $1/p$ if $b_p>0$ is even.
It is at most one for $p\ge5$, and at most $4/3$ for $p=3$.
For $2\mid D$ the factor is $\kappa_2=2^{(b\bmod 2)-\delta}4^{q_2}$.
The possible values are
\[
\begin{array}{c l cc}
\toprule
\delta & b & q_2 & \kappa_2\\
\midrule
 2 & \text{even}                 & 1 & 1\\
 2 & 1                           & 1 & 2\\
 2 & \text{odd},\ b\ge3          & 0 & 1/2\\
\addlinespace[2pt]
 3 & \text{even},\ b\ne2         & 1 & 1/2\\
 3 & 2                           & 2 & 2\\
 3 & \text{odd}                  & 1 & 1\\
\bottomrule
\end{array}
\]
Thus $\kappa_2\le 2<(1+1/2)^2$ and
$\kappa_3\le4/3<(1+1/3)^2$ whenever the respective primes ramify.
\end{proof}

\begin{example}\label{ex:dyadic}
Let $K=\Q(\sqrt{-30})$, so $D=-120$ and $h_K=4$.
The reduced primitive positive definite forms of discriminant $-120$
are $[1,0,30]$, $[2,0,15]$, $[3,0,10]$ and $[5,0,6]$.
For $\mm=2\pp_3$ we have $n=2$, $r=3$, $s=1$, $b=2$ and
$\tau=0$. Thus $q_2=2$ and $I_K(\mm)=1$. Replacing $\mm$ by
$\pp_2\mm$ raises $b$ to $3$, lowers $q_2$ to $1$ and gives index $2$.
By Theorem~\ref{thm:criterion} the first module can be realized over
$\Q^{\ab}$, whereas the second requires even base degree.
\end{example}

\section{Unconditional bounds}\label{sec:uncond}

\subsection{Finiteness and the size of the parameters}
For each $\xi>0$ the elementary estimates
\[
 2^{\omega(Q)}\ll_\xi Q^\xi,\qquad
 P_D(n)\ge \frac{\varphi(n)}{n}\gg_\xi n^{-\xi}
\]
follow by bounding $2$ and $(1-1/p)^{-1}$ by $p^\xi$ outside a
finite set of primes. Here $\varphi$ is Euler's totient function.
Siegel's theorem \cite{Siegel} gives $h_K\gg_\xi Q^{1/2-\xi}$.
Consequently every conjugation-stable $\mm$ with $I_K(\mm)\mid d$
satisfies, by \eqref{eq:coarse},
\begin{equation}\label{eq:power}
 d\gg_\xi Q^{1/2-2\xi} n^{1-\xi}
 \ge (Qn^2)^{1/2-2\xi}\qquad(0<\xi<1/4).
\end{equation}
In particular,
\begin{equation}\label{eq:polynomial}
 Qn\le Qn^2\ll d^4,\qquad
 \N\mm=n^2r\le Qn^2\ll_\ep d^{2+\ep}.
\end{equation}
For the first estimate take $\xi=1/8$ and for the second take
$\xi=\ep/(4(2+\ep))$. The constants obtained this way are ineffective.

\begin{proof}[Proof of \eqref{eq:extremum} and the unconditional estimate for $M(d)$]
Fix $d$. By \eqref{eq:polynomial} there are only finitely many pairs
$(K,\mm)$ satisfying the conditions on the right of
\eqref{eq:extremum}. The degree criterion realizes every corresponding
norm as the order of a subgroup of rational torsion over a suitable
$\Fab$.

Conversely, suppose first that $E/\Fab$ has maximal CM order $\OK$
and $K\nsubseteq F$. Since $\Q^{\ab}\subseteq\Fab$, the hypotheses
of Lemma~\ref{lem:module} hold. For each $m\ge1$, the subgroup
$E(\Fab)[m]$ is $E[\mm]$ for a conjugation-stable ideal satisfying
$I_K(\mm)\mid d$. Thus every such subgroup has order at most the
maximum on the right of \eqref{eq:extremum}. A finite set of torsion
points lies in one of these subgroups, by taking the least common
multiple of the point orders. This bounds the full torsion group by
the same maximum. Lemma~\ref{lem:ascent} extends the bound to every
order in $K$. This proves \eqref{eq:extremum}, and the second estimate
in \eqref{eq:polynomial} proves the unconditional upper bound.
\end{proof}

\subsection{A fixed CM field}
For fixed $K$ the ramified factors are bounded. The split primes
alone determine the maximal growth of $P_D(n)^{-2}$.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For $z\ge3$ put
\[
 B_K(z)=\prod_{\substack{p\le z\\ \chi_D(p)=1}}(1-1/p)^{-2}.
\]
Multiplication of the local factors gives
\begin{equation}\label{eq:split}
 B_K(z)=
 \prod_{\substack{p\le z\\p\nmid D}}(1-1/p)^{-1}
 \prod_{p\le z}(1-\chi_D(p)/p)^{-1}
 \prod_{\substack{p\le z\\\chi_D(p)=-1}}(1-1/p^2).
\end{equation}
The middle product tends to $L_D>0$ by the prime number theorem in
arithmetic progressions for the fixed modulus $Q$ and partial
summation. The last product converges absolutely to a positive number.
Mertens' theorem therefore gives $B_K(z)\sim c_K\log z$ for some
$c_K>0$ (see \cite{Davenport}).

For an ideal counted in \eqref{eq:extremum}, the lower estimate
in \eqref{eq:coarse} and $r\le Q$ give
$\N\mm\ll_K d^2P_D(n)^{-2}$. Only split primes can increase
$P_D(n)^{-2}$. Take $z=\max\{3,\log n\}$. At most
$\log n/\log z$ prime factors of $n$ exceed $z$, so
\[
 P_D(n)^{-2}\le B_K(z)\exp\left(\frac{4\log n}{z\log z}\right)
 \ll_K \log\log(3n).
\]
By \eqref{eq:polynomial} this proves $M_K(d)\ll_K d^2\log\log(3d)$.

For the reverse inequality along a sequence, let
$n_z=\prod_{p\le z,\,\chi_D(p)=1}p$ and
$d_z=I_K(n_z\OK)$. Then $n_z\to\infty$ and
$d_z\to\infty$ by \eqref{eq:polynomial}. The degree criterion and
the upper estimate in \eqref{eq:coarse} yield
\[
 \frac{M_K(d_z)}{d_z^2}\ge \frac{n_z^2}{d_z^2}
 \ge \frac{P_D(n_z)^{-2}}{h_K^2}=\frac{B_K(z)}{h_K^2}.
\]
Since $d_z\le h_K n_z$ and $\log n_z\le\sum_{p\le z}\log p\ll z$,
we have $\log\log d_z\le\log z+O_K(1)$. The asymptotic for $B_K(z)$
proves positivity of the limit superior.
\end{proof}

\Needspace{10\baselineskip}
\section{The lower bound from the different}\label{sec:lower}

The lower bound in Theorem~\ref{thm:main} comes from curves defined
over their base fields. No twist over the infinite extension is needed.

\begin{lemma}\label{lem:different}
Let $E/F$ be an elliptic curve with geometric endomorphism ring $\OK$.
For the different $\dK=(\sqrt D)$ one has
\[
 E[\dK]\subseteq E(\Fab),\qquad \#E[\dK]=Q .
\]
\end{lemma}

\begin{proof}
The ideal $\dK$ is stable under conjugation, so $E[\dK]$ is stable
under $G_F=\Gal(\Qbar/F)$. For each $\alpha\in\OK$ the difference
$\alpha-\bar\alpha$ lies in $\dK$. Thus the two possible actions of
$G_F$ on $\OK$ induce the same action on $\OK/\dK$. In particular,
\[
 \sigma(\alpha P)=\sigma(\alpha)\sigma(P)=\alpha\sigma(P)
 \qquad(\sigma\in G_F,\ P\in E[\dK]).
\]
The Galois image on the free rank-one $\OK/\dK$-module $E[\dK]$
therefore lies in the abelian group $(\OK/\dK)^\times$. Hence its points are
rational over $\Fab$, and their number is $\N\dK=Q$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
For each $D<-4$ the principal singular modulus $j_K=j(\C/\OK)$ is
real, since the lattice $\OK$ is invariant under conjugation.
Set $F_K=\Q(j_K)\subset\R$. The extension $K(j_K)/K$ is the Hilbert
class field, so $K\cap F_K=\Q$ gives
\[
 [F_K:\Q]=h_K .
\]
Choose an elliptic curve over $F_K$ with $j$-invariant $j_K$.
It has geometric endomorphism ring $\OK$ and $K\nsubseteq F_K$.
Lemma~\ref{lem:different} and \eqref{eq:class} imply
\begin{equation}\label{eq:obstruction}
 M(h_K)\ge Q,\qquad
 \frac{M(h_K)}{h_K^2}\ge\frac{\pi^2}{L_D^2}.
\end{equation}

By Joshi's theorem \cite[Theorem 1]{Joshi}, in the form recorded in
\cite[Proposition 3.1]{BP}, there is a sequence of primes
$p\equiv3\pmod4$ tending to infinity for which
\[
 L(1,\chi_{-p})\le\frac{\pi^2}{6e^\gamma\log\log p}.
\]
Take $D=-p$ with $p>3$. Lemma~\ref{lem:classes} gives
$\Cl(K)[2]=1$, so $d_p=h_K$ is odd. Siegel's theorem and the class
number formula give $p^{1/4}\ll d_p\ll\sqrt p/\log\log p$ along this
sequence. Hence $d_p\to\infty$ and
$\log\log d_p=\log\log p+O(1)$. Substitution in
\eqref{eq:obstruction} now yields
\[
  \frac{M(d_p)}{d_p^2(\log\log d_p)^2}
  \ge \frac{36e^{2\gamma}}{\pi^2}
       \left(\frac{\log\log p}{\log\log d_p}\right)^2 .
\]
The right-hand side tends to the claimed lower bound.
\end{proof}

The same examples explain a difficulty with the unconditional upper
bound. Any estimate $M(d)\le C d^2(\log\log d)^2$ for all sufficiently
large $d$ would force
\begin{equation}\label{eq:needed}
 L_D\ge\frac{\pi}{\sqrt C\,\log\log h_K}\gg_C\frac{1}{\log\log Q}
 \qquad(Q\longrightarrow\infty).
\end{equation}
Indeed, $h_K\to\infty$ and $h_K\ll\sqrt Q\log Q$ by
\eqref{eq:class} and the elementary bound $L_D\ll\log Q$ obtained by
summing to $Q$ and estimating the tail by periodicity. To bound all
the norms in \eqref{eq:extremum}, we will need to control $L_D P_D(n)$
also when $n$ varies.

\section{The upper bound from a short Euler product}\label{sec:upper}

Assume QGRH throughout this section. The product $L_D P_D(n)$ in
\eqref{eq:weight} is itself a Dirichlet $L$-value. Put $q=Qn$ and let
$\psi$ be the character modulo $q$ induced by $\chi_D$. Then
\begin{equation}\label{eq:induced}
  L(s,\psi)=L(s,\chi_D)\prod_{p\mid n}(1-\chi_D(p)p^{-s}),
  \qquad L(1,\psi)=L_D P_D(n).
\end{equation}
Every prime dividing $q$ is absent from the Euler product on the left.
Keeping track of these primes will compensate for the ramified factors
in Proposition~\ref{prop:exact}.

\begin{lemma}\label{lem:short}
For $q$ sufficiently large set
\[
 y=(\log q)^2(\log\log q)^6,\qquad
 B_y(q)=\prod_{\substack{p\le y\\p\mid q}}(1+1/p).
\]
Uniformly for $Qn=q\to\infty$ one has
\begin{equation}\label{eq:analytic}
 L_D P_D(n)\ge
 \left(\frac{\pi^2}{12e^\gamma}+o(1)\right)
 \frac{B_y(q)}{\log\log q}.
\end{equation}
\end{lemma}

\begin{proof}
The character $\psi$ is nonprincipal. The additional factors in
\eqref{eq:induced} have no zeros in $\Re s>0$. Hence QGRH guarantees
that $L(s,\psi)$ has no zeros in the rectangle
\[
 \tfrac12<\Re s\le1,\qquad |\Im s|\le y+3 .
\]
Apply the short Dirichlet polynomial estimate of Granville and
Soundararajan \cite[Lemma 2.1]{GS} at $s=1$, with $\sigma_0=1/2$.
For $\log y>4$ their parameter $\sigma_1$ equals $1/2+1/\log y$.
Writing $\Lambda_{\mathrm{vM}}$ for the von Mangoldt function, we get
\begin{equation}\label{eq:short}
 \log L(1,\psi)=
 \sum_{2\le a\le y}\frac{\Lambda_{\mathrm{vM}}(a)\psi(a)}{a\log a}
 +O\left(\frac{\log q\,(\log y)^2}{\sqrt y}\right).
\end{equation}
The error is $O(1/\log\log q)$. Completing the prime powers in the
sum costs at most
\[
 \sum_{p\le y}\ \sum_{\substack{k\ge2\\p^k>y}}\frac1{kp^k}
 \ll \sum_{p\le\sqrt y}\frac1y+\sum_{p>\sqrt y}\frac1{p^2}
 \ll y^{-1/2},
\]
where the first bound follows by summing geometric series.
Exponentiating \eqref{eq:short} gives
\[
 L(1,\psi)=\bigl(1+O(1/\log\log q)\bigr)
              \prod_{p\le y}(1-\psi(p)/p)^{-1}.
\]
At $p\nmid q$ the local factor is at least $(1+1/p)^{-1}$, and at
$p\mid q$ it equals one. Thus the product is bounded below by
\[
 B_y(q)\prod_{p\le y}(1+1/p)^{-1}
 = B_y(q)\prod_{p\le y}(1-1/p)\prod_{p\le y}(1-1/p^2)^{-1}.
\]
The last two products together are asymptotic to
$\pi^2/(6e^\gamma\log y)$ by Mertens' theorem and $\zeta(2)=\pi^2/6$.
Since $\log y=(2+o(1))\log\log q$, this gives \eqref{eq:analytic}.
The error is uniform in $D$ and $n$.
\end{proof}

Taking $n=1$ in Lemma~\ref{lem:short} also makes the bound
$Qn^2\ll d^4$ in \eqref{eq:polynomial} effective under QGRH.
Indeed, the estimates in the lemma are effective and give
$h_K\gg\sqrt Q/\log\log(3Q)\gg Q^{3/8}$ by \eqref{eq:class}.
This replaces Siegel's theorem in \eqref{eq:power} with $\xi=1/8$.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
For $D<-4$ and $y\ge3$, Proposition~\ref{prop:exact} gives
\begin{equation}\label{eq:cancel}
 \kappa(D,\mm)\le
 \prod_{\substack{p\mid D\\p\le3}}(1+1/p)^2
 \le B_y(q)^2.
\end{equation}
Inserting \eqref{eq:analytic} and \eqref{eq:cancel} into
\eqref{eq:weight}, we obtain, uniformly for $I_K(\mm)\mid d$,
\[
 \N\mm\le
 \left(\frac{144e^{2\gamma}}{\pi^2}+o(1)\right)
       d^2(\log\log q)^2
 \qquad(q=Qn\to\infty).
\]
In particular, neither $2$ nor $3$ contributes an extra constant.

To pass to the maximum at each degree, fix $\ep>0$. Above a threshold
$q_0(\ep)$ the coefficient in parentheses is at most
$144e^{2\gamma}/\pi^2+\ep$. By \eqref{eq:polynomial},
$\log\log q\le\log\log d+O(1)$ uniformly as $d\to\infty$.
For $q<q_0(\ep)$ the norm is bounded by $Qn^2\le q_0(\ep)^2$.
The fields of discriminant $-3$ and $-4$ contribute at most
$O(d^2\log\log(3d))$ by Theorem~\ref{thm:fixed}. Taking the maximum
in \eqref{eq:extremum}, dividing by $d^2(\log\log d)^2$ and letting
$\ep\to0$ proves the upper bound.
\end{proof}

\subsection{The remaining factor of four}
The lower construction uses $n=1$ and the different of a field of
prime discriminant. The constant in Joshi's estimate is twice the
constant in \eqref{eq:analytic}. This ratio is squared in
\eqref{eq:weight}. In particular, a uniform version of
\eqref{eq:analytic} with $\pi^2/(6e^\gamma)$ in place of
$\pi^2/(12e^\gamma)$ would give $\Lambda=36e^{2\gamma}/\pi^2$.
The necessary estimate \eqref{eq:needed} concerns primitive characters
alone. The sufficient estimate here also tracks the Euler factors
removed at primes dividing the level.

\subsection*{Acknowledgment of AI assistance}
AI tools were used extensively in developing and checking the
arguments and in drafting and revising the manuscript. The proofs
have not been formally verified in a proof assistant.

\end{document}